\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\sll}{\mathfrak{sl}_2}
\newcommand{\Prim}{\mathrm{Prim}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\tr}{\operatorname{tr}}
\title{Almost every polynomial over $\F_2$ is the denominator of a fraction with partial quotients of degree at most two}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $N(g)$ be the number of fractions $f/g$ over $\F_2[T]$ all of whose partial quotients have degree $1$ or $2$; Mesirov and Sweet conjectured that $N(g)>0$ for every $g$. We prove that the proportion of polynomials $g$ of degree $d$ with $N(g)>0$ tends to $1$ as $d\to\infty$, and more precisely that $N(g)\,2^d/\sum_{\deg h=d}N(h)$ is close in mean square to the singular series $2\varphi(g)/|g|$. The proof combines the uniform tail bound of the companion note (positive proportion) with two new ingredients: (i) for every modulus $m$, the matrices of the letters act transitively on the primitive vectors modulo $m$, and generate $\mathrm{SL}_2(\F_2[T]/P^e)$ for every prime power, with explicit elements in characteristic $2$; (ii) a joint equidistribution statement for the continuant modulo $m$ and its leading coefficients. No rate is obtained, and the conjecture for every $g$ remains open. Nothing in this note has been checked by a third party.
\end{abstract}

\section{Statement}
We use the notation of \cite{PP}. $A=\F_2[T]$; a \emph{letter} is a polynomial of degree $1$ or $2$; $W_n$ is the set of words of degree $n$, $F_n=|W_n|=2^n\operatorname{Fib}(n+1)$; $K(w)$ is the continuant of the word $w$; $M_c=\left(\begin{smallmatrix}c&1\\1&0\end{smallmatrix}\right)$, $M_w=M_{c_1}\cdots M_{c_r}$, $b_w=(1,0)M_w=(K(w),K(w^-))$, $c_w=M_w\binom10=(K(w),K(w_f))^{\mathsf T}$, where $w^-$ (resp.\ $w_f$) is $w$ without its last (resp.\ first) letter; $N(g)=\#\{w\in W_d:K(w)=g\}$ for $\deg g=d$; $|x|=2^{\deg x}$; $e(x)=(-1)^{\res x}$ with $\res x$ the coefficient of $T^{-1}$; $\varphi_0=(1+\sqrt5)/2$. For $g\in A$ let $\varphi(g)=|(A/g)^\times|$.

\begin{theorem}[density one]\label{D}
\[\lim_{d\to\infty}\frac{\#\{g\in A:\ \deg g=d,\ N(g)>0\}}{2^d}=1 .\]
\end{theorem}
More precisely (Section~\ref{assembly}): for every $\epsilon>0$ there is $y$ such that, for $d$ large, the mean over $g$ of degree $d$ of $\bigl|N(g)2^d/F_d-\mathfrak S_y(g)\bigr|^2$ is $<\epsilon$, where $\mathfrak S_y(g)$ is the truncation to primes of degree $\le y$ of the Euler product $\mathfrak S(g)=2\varphi(g)/|g|$.

The proof assembles three results:
\begin{itemize}
\item[(T)] the \emph{uniform tail} of \cite{PP}: the contribution of the strata $(L,\kappa)$ decays geometrically in $L$ and $\kappa$, uniformly in $d$ (Proposition~\ref{tail});
\item[(L)] Theorem~\ref{L}: modulo every $m$, the letters act transitively on the primitive vectors;
\item[(E)] Theorem~\ref{E}: joint equidistribution of $b_w$ modulo $m$ and of the leading coefficients of $K(w)$.
\end{itemize}

\paragraph{Status.} The proof is written in full below. Its computable links have been checked numerically (Section~\ref{num}). It has not been read by anyone else. No rate of convergence is obtained: Theorem~\ref{E} is not uniform in $m$, and a rate would require a uniform spectral gap in characteristic $2$, which is open; so no explicit bound on the number of exceptions of degree $d$ follows. The conjecture for \emph{every} $g$ \cite{MS,Mal} remains open; it has been verified by computer up to degree $33$ \cite{Hex}. To the author's knowledge no density result of this kind was previously known over a finite field; the author has searched the literature but cannot exclude prior work. The overall scheme (major arcs, singular series, tail) is that of Bourgain and Kontorovich \cite{BK}.

\paragraph{Production.} The mathematical content, the computations and the writing of this note were produced by Claude (Anthropic) under the author's direction. Nothing has been checked by a third party.

\section{The group of the letters}
Let $B=\{b\in A:\deg b\le2\}$, $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, $U(x)=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$, $L(x)=JU(x)J$, $D(\lambda)=\mathrm{diag}(\lambda,\lambda^{-1})$, and $E_{12},E_{21}$ the elementary matrices. Let $G\subset\SL(A)$ be the group generated by the $M_c$, $c$ a letter. For two letters of the same degree, $M_cM_{c'}^{-1}=U(c+c')$ and, the $M_c$ being symmetric, $M_{c'}^{-1}M_c=L(c+c')$; hence $U(b),L(b)\in G$ for $b\in\{1,T,T+1\}$, then $J=U(1)L(1)U(1)\in G$, and $U(c)=M_cJ\in G$ for every letter $c$. So $U(b),L(b)\in G$ for all $b\in B$, and $G$ is stable under transposition. For $m\in A$ non-zero, $H_m$ is the image of $G$ in $\SL(A/m)$; it is also the image of the \emph{semigroup} of words (a finite semigroup of invertible matrices is a group). Let $O_m=H_me_1$ be the orbit of the column vector $e_1$, and $\Prim(m)$ the set of primitive vectors modulo $m$ (vectors whose coordinates generate the unit ideal).

For a column vector $c=(c_1,c_2)^{\mathsf T}$ and $b\in A$ put
\[t_c(b)=\begin{pmatrix}1+bc_1c_2&bc_1^2\\ bc_2^2&1+bc_1c_2\end{pmatrix},\qquad\text{so that}\quad t_{ge_1}(b)=g\,U(b)\,g^{-1}\quad(g\in\SL).\]
Hence $t_c(b)\in H_m$ whenever $c\in O_m$ and $b\in B$.

\begin{lemma}[product of two transvections]\label{kappa} For $c'=U(1)c=(c_1+c_2,c_2)^{\mathsf T}$,
\[t_c(b)\,t_{c'}(b)=I+bc_2^2\,(I+E_{12})+b^2c_2^2\begin{pmatrix}c_1c_2&c_1^2+c_1c_2\\ c_2^2&c_1c_2+c_2^2\end{pmatrix}.\]
\end{lemma}
\begin{proof} Direct computation in characteristic $2$.
\end{proof}

\section{The local theorem}
\begin{theorem}[transitivity]\label{L} For every non-zero $m\in A$, $O_m=\Prim(m)$. Moreover $H_{P^e}=\SL(A/P^e)$ for every irreducible $P$ and every $e\ge1$.
\end{theorem}
The proof occupies this section. Throughout, $P$ is irreducible of degree $n$, $q=|P|=2^n$, and $\tau=T\bmod P$.

\subsection{Prime level}
For $P=T$ or $T+1$, $H_P=\SL(\F_2)$, generated by $U(1),L(1)$. Let $n\ge2$. $H_P$ contains the Klein four-group $\{U(x):x\in\F_2+\F_2\tau\}$ and $\langle U(1),L(1)\rangle\simeq S_3$. By Dickson's classification of the subgroups of $\SL(\F_{2^n})$ \cite[II.8.27]{Hup}, a subgroup containing a Klein four-group and a copy of $S_3$ is not cyclic, not dihedral of order twice an odd number, not $A_4$ (which has no subgroup of order $6$), and not contained in a Borel subgroup (there every involution lies in the normal Sylow $2$-subgroup, so involutions cannot generate an element of order $3$); it is therefore conjugate to $\SL(\F_{2^k})$ for some $k\mid n$. As $\tr(U(\tau)L(1))=\tau$ generates $\F_q$, $k=n$: $H_P=\SL(\F_q)$.

\subsection{Lifting: framework}
Let $e\ge1$ and assume $H_{P^e}=\SL(A/P^e)$. Let
$N_e=H_{P^{e+1}}\cap\ker\bigl(\SL(A/P^{e+1})\to\SL(A/P^e)\bigr)$. The kernel is $\{I+P^eX:\tr X=0\}\simeq\sll(\F_q)$, abelian, and $N_e$ is a subgroup of it stable under the adjoint action of $\SL(\F_q)$. We have $H_{P^{e+1}}=\SL(A/P^{e+1})$ if and only if $N_e=\sll(\F_q)$. Let $Z=\F_q\cdot I$ (the scalars; in characteristic $2$, $I\in\sll$).
\begin{lemma}\label{module} If $q\ge4$ and $N_e\not\subset Z$, then $N_e=\sll(\F_q)$.
\end{lemma}
\begin{proof} For $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$, $gE_{12}g^{-1}=a^2E_{12}+c^2E_{21}+acI$. Thus $\sll/Z\simeq\F_q^2$ with an action under which $\SL(\F_q)$ is transitive on non-zero vectors; the image of $N_e$ in $\sll/Z$ is a non-zero stable additive subgroup, hence everything. So $E_{12}+zI\in N_e$ for some $z$; conjugating by $D(\lambda)$ with $\lambda^2\ne1$ and adding, $(\lambda^2+1)E_{12}\in N_e$, then $\F_qE_{12}\subset N_e$ (conjugation by the $D(\mu)$), likewise $\F_qE_{21}$, and finally $acI\in N_e$ for all $a,c$ by the formula above.
\end{proof}

\subsection{From $P$ to $P^2$ ($n\ge2$)}
Identify $A/P^2=\F_q[\varepsilon]$ with $\varepsilon=T+T^q$: indeed $T^q+T$ is squarefree and divisible by $P$, so $\varepsilon$ generates the maximal ideal and $\varepsilon^2=0$; $T^q$ is the Teichm\"uller representative of $\tau$ (as $(T^q)^q=(T+\varepsilon)^q=T^q$), so that, writing $\tau$ for it, $T=\tau+\varepsilon$ and $T^2=\tau^2$.

\emph{Assume $N_1\subset Z$.} Then two elements of $H_{P^2}$ with the same image modulo $P$ differ by a scalar $1+\varepsilon z$.

\emph{Step 1: lifts of $L(x)$ are lower triangular.} For $h\in H_{P^2}$ with $h_{12}\equiv0\pmod P$ write $h_{12}=\varepsilon b'$ and $\chi(h)=\bar h_{11}\bar b'\in\F_q$ (bars denote reduction modulo $P$). A scalar $1+\varepsilon z$ changes neither $b'$ nor $h_{11}$ modulo $P$, so $\chi(h)$ depends only on $h\bmod P$. The $(1,2)$ entry of $hh'$ is $\varepsilon(h_{11}b'_{h'}+b'_hh'_{22})$ and $h'_{11}h'_{22}\equiv1$, whence $\chi(hh')=\chi(h)+\bar h_{11}^{\,2}\chi(h')$. Let $c(x)$ be the value of $\chi$ on the lifts of $L(x)$, $x\in\F_q$; $c$ is additive. If $h_\lambda$ is a lift of $D(\lambda)$ and $h$ a lift of $L(x)$, the cocycle relation gives $\chi(h_\lambda hh_\lambda^{-1})=\lambda^2c(x)$, and $D(\lambda)L(x)D(\lambda)^{-1}=L(\lambda^{-2}x)$: so $c(\lambda^{-2}x)=\lambda^2c(x)$. Now $L(1)\in G$ has $(1,2)$ entry $0$: $c(1)=0$, hence $c(\lambda^{-2})=0$ for all $\lambda\in\F_q^\times$, i.e.\ $c=0$.

\emph{Step 2: an additive section.} By Step 1 a lift of $L(x)$ is $g=\left(\begin{smallmatrix}1+\varepsilon a&0\\ y&1+\varepsilon a\end{smallmatrix}\right)$ with $y\equiv x$. The quantity $Y=y+\varepsilon xa$ is unchanged by scalars, hence is a function $Y(x)$ of $x$ alone; multiplying two lifts gives $Y(x+x')=Y(x)+Y(x')$. Thus $Y(x)=x+\varepsilon f(x)$ with $f:\F_q\to\F_q$ additive, $f(x)=\sum_{0\le j<n}f_jx^{2^j}$. Let $h_\lambda=D(\lambda)(I+\varepsilon X)$ be a lift of $D(\lambda)$ in $H_{P^2}$, with $X_{12}=\beta_\lambda$. Since $[X,L(x)]=\beta_\lambda x\,I$, conjugation by $I+\varepsilon X$ replaces $a$ by $a+\beta_\lambda x$ and leaves $y$ unchanged; conjugation by $D(\lambda)$ multiplies $y$ by $\lambda^{-2}$. Hence $Y(\lambda^{-2}x)=\lambda^{-2}\bigl(Y(x)+\varepsilon\beta_\lambda x^2\bigr)$, that is
\[f(\lambda^{-2}x)=\lambda^{-2}f(x)+\lambda^{-2}\beta_\lambda x^2\qquad(\lambda\in\F_q^\times,\ x\in\F_q).\]
Comparing the coefficients of $x^{2^j}$ for $j\ne1$ (both sides are polynomials of degree $<q$): $f_j(\lambda^{-2^{j+1}}+\lambda^{-2})=0$ for all $\lambda$. For $2\le j\le n-1$ there is $\lambda$ with $\lambda^{2(2^j-1)}\ne1$, because $2^n-1\nmid 2^j-1$; so $f_j=0$ and $f(x)=\kappa x+vx^2$.

\emph{Step 3: contradiction.} The elements $L(1),L(T^2),L(T)$ of $G$ are lifts of $L(1),L(\tau^2),L(\tau)$ with $a=0$ and $y=1$, $\tau^2$, $\tau+\varepsilon$. Hence $f(1)=0$, $f(\tau^2)=0$, $f(\tau)=1$: $\kappa+v=0$, $\kappa\tau^2+v\tau^4=0$, $\kappa\tau+v\tau^2=1$. The first two give $\kappa(\tau+\tau^2)^2=0$, so $\kappa=v=0$ since $\tau\notin\F_2$; the third then fails.

Therefore $N_1\not\subset Z$, and $H_{P^2}=\SL(A/P^2)$ by Lemma~\ref{module}.

\subsection{From $P^e$ to $P^{e+1}$, $e\ge2$ ($n\ge2$): explicit elements}\label{explicit}
For $c\in O_{P^{e+1}}$ and $b\in B$ put $\kappa(b,c)=t_c(b)\,t_{U(1)c}(b)\in H_{P^{e+1}}$. If $c_2=P^iy$ with $i\ge1$, Lemma~\ref{kappa} gives, modulo $P^{2i+2}$,
\begin{equation}\label{kexp}
\kappa(b,c)\equiv I+P^{2i}\Bigl[by^2\,I+\bigl(by^2+b^2y^2c_1^2\bigr)E_{12}\Bigr]+P^{3i}\,b^2y^3c_1\,(I+E_{12}),
\end{equation}
and the squares $y^2$, $c_1^2$ depend, modulo $P^2$, only on $y$ and $c_1$ modulo $P$. The columns used below are prescribed modulo $P^{i+1}$ with $i+1\le e$; they lie in the orbit because $H_{P^{i+1}}$ is everything and $O_{P^{e+1}}$ maps onto $O_{P^{i+1}}$.

\emph{Even level $e=2i$.} With $b=1$ and $c\equiv(T,P^i)$: $\kappa\equiv I+P^{2i}\bigl(I+(1+T^2)E_{12}\bigr)\pmod{P^{2i+1}}$, not scalar since $T\not\equiv1\pmod P$.

\emph{Odd level $e=2i+1$.} Write $P=u^2+Tv_0^2$ (even and odd parts); $u$ and $v_0$ are non-zero of degree $<n$, hence invertible modulo $P$. Let $c_A\equiv Tv_0u^{-1}\pmod P$ and
\[\kappa_A=\kappa\bigl(1,(c_A,P^iu)\bigr),\qquad\kappa_B=\kappa\bigl(T,(1,P^iv_0)\bigr).\]
By \eqref{kexp}, $\kappa_A\kappa_B\equiv I+P^{2i}\bigl[\alpha I+(\alpha+w^2)E_{12}\bigr]+P^{3i}\gamma(I+E_{12})\pmod{P^{2i+2}}$ with $\alpha=u^2+Tv_0^2=P$, $w=uc_A+Tv_0\equiv0\pmod P$ (so $w^2\equiv0\pmod{P^2}$), and $\gamma=u^3c_A+T^2v_0^3\equiv Tv_0(u^2+Tv_0^2)\equiv0\pmod P$. Hence
\[\kappa_A\kappa_B\equiv I+P^{2i+1}(I+E_{12})\pmod{P^{2i+2}},\]
a non-scalar element of $N_{2i+1}$.

In both cases $N_e\not\subset Z$, so $H_{P^{e+1}}=\SL(A/P^{e+1})$ by Lemma~\ref{module}. By induction, $H_{P^e}=\SL(A/P^e)$ for all $e$ when $n\ge2$.

\subsection{The block $T^a(T+1)^b$}
\begin{proposition}\label{bloc} $O_m=\Prim(m)$ for $m=T^a(T+1)^b$.
\end{proposition}
\begin{proof} Induction on $a+b$; the cases $m=T$, $T+1$, $T(T+1)$ are checked directly ($3$, $3$ and $9$ vectors). By the symmetry $T\mapsto T+1$ it suffices to pass from $m$ to $mT$ with $a\ge1$. Put $x=1$ if $a$ is odd, $x=2$ otherwise, $i=(a-x)/2$, $j=\lceil b/2\rceil$, $\beta=T^x\in B$. By the induction hypothesis ($T^{i+1}(T+1)^j$ divides $m$) there is $c\in O_{mT}$ with $c\equiv(1,T^i(T+1)^j)$ modulo $T^{i+1}(T+1)^j$. Then $\beta c_2^2=m\cdot u$ with $u\equiv1\pmod T$, and Lemma~\ref{kappa} gives
$\kappa=t_c(\beta)t_{U(1)c}(\beta)\equiv I+m(I+E_{12})\pmod{mT}$. So $\kappa e_2=e_2+m(1,1)^{\mathsf T}$ and $(J\kappa J)e_2=e_2+m(0,1)^{\mathsf T}$; as $\kappa$ and $J\kappa J$ are congruent to $I$ modulo $m$ and $T\mid m$, the fibre of $O_{mT}$ above $e_2$ contains the four vectors $e_2+m\,\F_2^2$. By transitivity at level $m$, all fibres are full.
\end{proof}
For $P=T$ or $T+1$ it follows that $H_{P^e}=\SL(A/P^e)$: the orbit being full, $H_{P^e}$ contains $t_{(u,0)}(b)=U(bu^2)$ for every unit $u$ and $b\in\{1,T\}$; squares of units span additively all squares, and $R=R^2+TR^2$ for $R=A/P^e$; so $H_{P^e}\supset U(R)$, then $L(R)$ by transposition, and these generate $\SL$ of a local ring.

\subsection{Gluing}
Let $m=m_0m_1$, $m_0=T^a(T+1)^b$, $m_1=\prod_{i\le r}P_i^{e_i}$ with distinct $P_i$ of degree $\ge2$, $q_i=|P_i|$. The groups $G_i=\SL(A/P_i^{e_i})$ are perfect ($q_i\ge4$), and $H_{m_1}$ maps onto each $G_i$.

\emph{Pairs.} Let $i\ne j$ and suppose the projection of $H_{m_1}$ to $G_i\times G_j$ is not onto. By Goursat's lemma there are proper normal subgroups $N_i\lhd G_i$, $N_j\lhd G_j$ and an isomorphism $G_i/N_i\simeq G_j/N_j$ sending the class of $g\bmod P_i^{e_i}$ to that of $g\bmod P_j^{e_j}$ for all $g\in G$. A proper normal subgroup of $G_i$ is contained in the kernel of reduction modulo $P_i$ (otherwise it maps onto the simple group $\SL(\F_{q_i})$ and $G_i/N_i$ is a perfect $2$-group, hence trivial). The isomorphism therefore induces an isomorphism $\SL(\F_{q_i})\simeq\SL(\F_{q_j})$, which is the composition of a field isomorphism $\sigma$ and an inner automorphism of $\mathrm{GL}_2$; in particular $\tr(g\bmod P_j)=\sigma(\tr(g\bmod P_i))$ for $g\in G$. With $g=U(T)L(1)$, of trace $T$: $\sigma$ sends $T\bmod P_i$ to $T\bmod P_j$, so $P_i(T)\equiv0\pmod{P_j}$ and $P_i=P_j$, a contradiction.

\emph{All factors.} Let $H\le\prod_{i\le r}G_i$ project onto every $G_i\times G_j$, the $G_i$ perfect. Then $H=\prod G_i$: by induction on $r$ the projection to the first $r-1$ factors is onto; for $x_1,\dots,x_{r-1}\in G_r$ choose $h_j\in H$ with $j$-th coordinate $1$ and last coordinate $x_j$; the iterated commutator $[\dots[[h_1,h_2],h_3],\dots,h_{r-1}]$ has trivial coordinates in positions $1,\dots,r-1$ and last coordinate $[\dots[x_1,x_2],\dots,x_{r-1}]$; such commutators generate $G_r$, which is perfect. So $H\supset1\times\dots\times1\times G_r$ and $H$ is everything. Thus $H_{m_1}=\prod G_i$.

\emph{Conclusion.} $H_{m_0}$ is solvable (the kernel of its reduction modulo $T(T+1)$ is a $2$-group, and the image lies in $S_3\times S_3$) and $H_{m_1}$ is perfect: they have no common non-trivial quotient, so by Goursat's lemma $H_m=H_{m_0}\times H_{m_1}$ and $O_m=O_{m_0}\times O_{m_1}=\Prim(m_0)\times\Prim(m_1)=\Prim(m)$, by Proposition~\ref{bloc} and the transitivity of $\SL$ of a local ring on primitive vectors. This proves Theorem~\ref{L}.

\section{Joint equidistribution}
For a word $w$ of degree $n$ let $u(w)=K(w)\,T^{-n}\in1+T^{-1}\F_2[[T^{-1}]]$, and for $k\ge0$ let $U_k$ be the multiplicative group $(1+T^{-1}\F_2[[T^{-1}]])$ modulo $T^{-k-2}$, of order $2^{k+1}$: $u(w)\bmod T^{-k-2}$ is the datum of the $k+1$ coefficients of $K(w)$ below the leading one.
\begin{theorem}\label{E} Let $m\in A$ be non-zero, $a\in A/m$, $k\ge0$ and $\psi$ a character of $U_k$. As $n\to\infty$,
\[\frac1{F_n}\sum_{w\in W_n}\psi\bigl(u(w)\bigr)\,e\!\left(\frac{aK(w)}m\right)\longrightarrow
\begin{cases}0&\text{if }\psi\ne1,\\[2pt] \displaystyle\frac1{|\Prim(m)|}\sum_{v\in\Prim(m)}e\!\left(\frac{av_1}{m}\right)&\text{if }\psi=1.\end{cases}\]
\end{theorem}
\begin{proof} Let $z_0=1/(2\varphi_0)$, so that $2z_0+4z_0^2=1$ and $F_n\asymp z_0^{-n}$.

\emph{Case $\psi=1$.} The letters act on the row vectors $\Prim(m)$ by the permutations $v\mapsto vM_c$; let $L_c$ be the corresponding permutation operators on $\ell^2(\Prim(m))$, $(L_cf)(v)=f(vM_c)$, and $\mathcal L(z)=z\sum_{\deg c=1}L_c+z^2\sum_{\deg c=2}L_c$. Then $\sum_{w\in W_n}f(b_w)$ is the value at $(1,0)$ of the coefficient of $z^n$ in $(I-\mathcal L(z))^{-1}f$. The constants and the space $V_0$ of functions of mean zero are stable; on constants the coefficient is $F_n$. On $V_0$, $\|\mathcal L(z)\|\le2|z|+4|z|^2\le1$ for $|z|\le z_0$. Suppose $\mathcal L(z)f=f$ with $|z|=z_0$ and $f\in V_0$. By strict convexity of the $\ell^2$ norm, equality in the triangle inequality forces $L_cf=\omega^{-\deg c}f$ for every letter $c$, with $\omega=z/z_0$; hence $f(vM_w)=\omega^{-\deg w}f(v)$ for all words. The set of differences $\deg X-\deg X'$ over pairs of words with $M_X\equiv M_{X'}\pmod m$ is a subgroup $g\mathbb Z$ with $g\ge1$; if $\zeta$ is a primitive $g$-th root of unity, $M_w\bmod m\mapsto\zeta^{\deg w}$ is a well-defined character $\chi$ of $H_m$ with $\chi(M_c)=\zeta^{\deg c}$; then $\chi(U(b))=\chi(L(b))=1$ for $b\in\{1,T,T+1\}$ (quotients of letters of the same degree), $\chi(J)=1$, and $\zeta=\chi(M_T)=\chi(U(T)J)=1$. So $g=1$: there are words $X,X'$ with $M_X\equiv M_{X'}$ and $\deg X=\deg X'+1$, whence $\omega=1$ unless $f=0$. With $\omega=1$, $f$ is invariant under $H_m$, which is transitive on $\Prim(m)$ (Theorem~\ref{L}, and $G$ is stable under transposition): $f$ is constant, so $f=0$. Thus $I-\mathcal L(z)$ is invertible on $V_0$ for all $|z|\le z_0$, hence on a larger disc, and the coefficient of $z^n$ in $(I-\mathcal L(z))^{-1}f$ is $O((z_0^{-1}-\eta)^n)=o(F_n)$ for $f\in V_0$. Apply this to $f(v)=e(av_1/m)$ minus its mean.

\emph{Case $\psi\ne1$: states.} Let $\rho_w=K(w^-)/K(w)$. Then $\rho_{wc}=1/(c+\rho_w)$ and $u(wc)=u(w)\,\iota_c(\rho_w)$ with $\iota_c(\rho)=cT^{-\deg c}(1+\rho/c)$. The map $\rho\mapsto1/(c+\rho)$ contracts distances by $|c|^{-2}$, so it is defined on the truncations of $\rho$ modulo $T^{-k-2}$, and $\iota_c(\rho)\bmod T^{-k-2}$ depends only on such a truncation. The state $\sigma=(v,\rho)$, $v=b_w\bmod m$, runs over a finite set $\Sigma$; write $\sigma c$ for the state after the letter $c$ and $u_\sigma(w)$ for the product of the increments $\iota$ along $w$ starting from $\sigma$; explicitly $u_\sigma(w)=T^{-\deg w}(1,\rho_\sigma)M_w\binom10$. For $f$ on $\Sigma$ put $(L_cf)(\sigma)=\psi(\iota_c(\rho_\sigma))f(\sigma c)$ and $\mathcal L(z)$ as above; the sum in the theorem is the value at the initial state of the coefficient of $z^n$ in $(I-\mathcal L(z))^{-1}f_a$, $f_a(v,\rho)=e(av_1/m)$, divided by $F_n$. In the sup norm $\|\mathcal L(z)\|\le1$ for $|z|\le z_0$. It suffices to show that $\mathcal L(z)f=f$ has no non-zero solution for $|z|=z_0$: then $I-\mathcal L(z)$ is invertible on a larger disc and the coefficients are $o(F_n)$.

Suppose $\mathcal L(z)f=f$, $f\ne0$, $|z|=z_0$, $\omega=z/z_0$, and let $\mathcal S$ be the set of states where $|f|$ is maximal. Equality in the triangle inequality at $\sigma\in\mathcal S$ gives $f(\sigma c)=\omega^{-\deg c}\psi(\iota_c(\rho_\sigma))^{-1}f(\sigma)$; so $\mathcal S$ is stable under the letters and, for $\sigma\in\mathcal S$ and every word $w$,
\begin{equation}\label{cob}
f(\sigma w)=\omega^{-\deg w}\,\psi\bigl(u_\sigma(w)\bigr)^{-1}f(\sigma).
\end{equation}
Let $U^{(i)}=\{u\equiv1\bmod T^{-i}\}\subset U_k$ and let $i\in[1,k+1]$ be maximal with $\psi$ non-trivial on $U^{(i)}$; as $U^{(i+1)}$ has index $2$ in $U^{(i)}$, $\psi=-1$ on $U^{(i)}\setminus U^{(i+1)}$. Fix $\sigma\in\mathcal S$. We construct two words $W_1,W_2$ of the same degree, with the same matrix modulo $m$, ending with the same long word $B$ (so that $\sigma W_1=\sigma W_2$, the $\rho$-component of the final state being determined by the last letters), and with $u_\sigma(W_1)/u_\sigma(W_2)\in U^{(i)}\setminus U^{(i+1)}$. Then \eqref{cob} gives $f(\sigma)=-f(\sigma)$, a contradiction.

\emph{Construction for $i=1$.} Here $\psi(u)$ is $(-1)$ to the coefficient of $T^{-1}$ in $u$, and the coefficient of $T^{-1}$ in $u_\sigma(w)$ is the sum over the letters of $w$ of their coefficient just below the leading one (the other contributions have valuation $\ge2$). Let $E$ be an even multiple of the exponent of $H_m$. From $M_TM_{T+1}^{-1}=U(1)=M_{T^2+1}M_{T^2}^{-1}$ we get $M_X\equiv M_{X'}\pmod m$ for $X=T\,(T{+}1)^{E-1}\,T^2$ and $X'=(T^2{+}1)\,T^{E}$, both of degree $E+2$, with sums $E-1$ (odd) and $0$. Take $W_1=XB$, $W_2=X'B$.

\emph{Construction for $i\ge2$.} For a word $y$ put $[y]=K(y_f)/K(y)$ and $[\bar y]=K(y^-)/K(y)$; these are the continued fractions $[0;y]$ of $y$ read forwards and backwards. From $M_p=K(p)\binom1{[p]}(1,[\bar p])+K(p)^{-1}E_{22}$ one gets, for words $p,q,B$ and up to a relative error $O(|K(p)|^{-2}+|K(q)|^{-2})$,
\[u_\sigma(pqB)\doteq u(p)u(q)u(B)\,(1+\rho_\sigma[p])(1+[\bar p][q])(1+[\bar q][B]).\]
Let $p,q$ be two words with $M_p\equiv M_q\equiv I\pmod m$, beginning with the same long word $s$, and $W_1=pqB$, $W_2=qpB$. Then $[p]$ and $[q]$ agree to any prescribed precision, and
\[\frac{u_\sigma(W_1)}{u_\sigma(W_2)}\doteq\frac{(1+xy)(1+x'y')}{(1+x'y)(1+xy')}=1+\frac{(x+x')(y+y')}{(1+x'y)(1+xy')},\]
with $x=[\bar p]$, $x'=[\bar q]$, $y=[s]$, $y'=[B]$, the error being smaller than $T^{-k-2}$ when $s$, $p$, $q$ are long. If two continued fractions $[0;\dots]$ agree on letters of total degree $t_0$ and then differ by letters $c\ne c'$, their sum has valuation $2t_0+\deg c+\deg c'-\deg(c+c')\in2t_0+\{1,2,3,4\}$; every integer $\ge1$ occurs. Choose the last letters of $p,q$ so that $x+x'$ has valuation $\alpha$, and the first letters of $s,B$ so that $y+y'$ has valuation $\beta$, with $\alpha+\beta=i$; the middles of $p$ and $q$ are completed by words realising the required elements of $H_m$ (every element of $H_m$ is the matrix of a word). Then the ratio lies in $U^{(i)}\setminus U^{(i+1)}$.
\end{proof}

\section{Assembly}\label{assembly}
We use the frequencies $\theta\in\Theta_d$, the sums $S(\theta)$, $r(\theta)=|S(\theta)|/F_d$, and the strata of \cite{PP}: $a/m$ is the last convergent of $\theta$ with $\deg m=L\le d/2$, and when $\theta\ne a/m$, $\theta=a/m+\beta$ with $|\beta|=2^{-(d-k)}$, $k=k(\theta)$.

\begin{proposition}[uniform tail, from \cite{PP}]\label{tail} Let $L_0\ge0$, $k_0\ge2$. Let $\mathcal Q\subset\Theta_d$ be the set of $\theta$ with $L(\theta)>L_0$, or $\theta\ne a/m$ and $k(\theta)>k_0$. Then, with $\rho_1=0.8494$, $\rho_2=0.6872$,
\[\limsup_{d\to\infty}\sum_{\theta\in\mathcal Q}r(\theta)^2\ \le\ \tau(L_0,k_0):=2713\sum_{L>L_0\ \text{or}\ \kappa>k_0}(6L+4\kappa+10)\,\rho_1^{\,L}\rho_2^{\,\kappa}\quad(L\ge0,\ \kappa\ge2),\]
and $\tau(L_0,k_0)\to0$ as $L_0,k_0\to\infty$.
\end{proposition}
\begin{proof} In the proof of Theorem~1 of \cite{PP}, regions A and B contribute $o(1)$ as $d\to\infty$, and they contain every $\theta$ with $L(\theta)\ge0.36d$ or $k(\theta)\ge0.4d-L$. The remaining $\theta$ are distributed in the sets $P(L,\kappa)$, each contributing at most $2713(6L+4\kappa+10)\rho_1^L\rho_2^\kappa$; the sets $P(L,2)$ and $P(L,\kappa)$, $3\le\kappa\le k_0$, with $L\le L_0$ do not meet $\mathcal Q$.
\end{proof}

Fix $y\ge1$, $\Pi_y=\prod_{\deg P\le y}P$, $L_0\ge\deg\Pi_y$, $k_0\ge2$, and $d\ge2L_0$. Split $\Theta_d$ into: the \emph{major} frequencies (the truncations to $d$ digits of the reduced fractions $a/m$ with $\deg m\le L_0$; these are exactly the $\theta$ with $L(\theta)\le L_0$ and $\theta=a/m$ or $k(\theta)<0$); the \emph{medium} ones ($L(\theta)\le L_0$, $0\le k(\theta)\le k_0$); and the tail $\mathcal Q$. Correspondingly
\[\frac{N(g)\,2^d}{F_d}=\sum_{\theta\in\Theta_d}\frac1{F_d}\sum_{w\in W_d}e\bigl(\theta(K(w)+g)\bigr)=\mathrm{Maj}(g)+\mathrm{Med}(g)+\mathrm{Tail}(g),\]
and by orthogonality the mean over $g$ of degree $d$ of $|\mathrm{Med}(g)+\mathrm{Tail}(g)|^2$ equals $\sum_{\text{medium}\,\cup\,\mathcal Q}r(\theta)^2$.

\emph{Medium frequencies.} For $k(\theta)=k\ge0$, $e(\beta K(w))=\pm(-1)^{\ell(w)}$ where $\ell$ is a linear form in the $k+1$ coefficients of $K(w)$ below the leading one, with coefficient $1$ on the lowest of them; so $e(\theta K(w))=\pm e(aK(w)/m)\,\Phi(u(w))$ with $\Phi$ a function on $U_k$ of mean zero. Expanding $\Phi$ in characters of $U_k$ (the trivial one does not occur), Theorem~\ref{E} gives $r(\theta)\to0$. The data $(a/m,k,\Phi)$ range over a finite set independent of $d$, so $\sum_{\text{medium}}r(\theta)^2\to0$.

\emph{Major frequencies.} If $\theta$ is the truncation of $a/m$, then $e(\theta(K(w)+g))=e(a(K(w)+g)/m)$ because $\deg(K(w)+g)<d$. By Theorem~\ref{E}, uniformly in $g$,
\[\mathrm{Maj}(g)\longrightarrow\mathfrak S_{L_0}(g):=\sum_{\deg m\le L_0}\ \sum_{a\bmod m,\ (a,m)=1}c(a/m)\,e(ag/m),\]
where $c(a/m)$ is the mean of $e(av_1/m)$ over $\Prim(m)$. This mean is multiplicative in $m$, equal to $-1/(|P|^2-1)$ for $m=P$ and to $0$ for $m=P^e$, $e\ge2$. With the Ramanujan sums, $\mathfrak S_{L_0}(g)=\sum_{m}\prod_{P\mid m}t_P(g)$ over squarefree $m$ of degree $\le L_0$, where $t_P(g)=-1/(|P|+1)$ if $P\mid g$ and $1/(|P|^2-1)$ otherwise. Put
\[\mathfrak S_y(g)=\prod_{\deg P\le y}\bigl(1+t_P(g)\bigr)\ \ge\ \sigma_y:=\prod_{\deg P\le y}\frac{|P|}{|P|+1}>0 ;\]
all $m\mid\Pi_y$ occur in $\mathfrak S_{L_0}$. The characters $g\mapsto e(ag/m)$, $\deg m\le L_0$, being orthonormal on the polynomials of degree $d\ge2L_0$, the mean over $g$ of $|\mathfrak S_{L_0}(g)-\mathfrak S_y(g)|^2$ is at most
\[\eta(y):=C_0\sum_{\deg P>y}\frac1{(|P|+1)^2(|P|-1)}=O(4^{-y}),\qquad C_0=\prod_P\Bigl(1+\frac1{(|P|+1)^2(|P|-1)}\Bigr).\]
The full product is $\mathfrak S(g)=\prod_P(1+t_P(g))=\zeta_A(2)\,\varphi(g)/|g|=2\varphi(g)/|g|$.

\emph{Conclusion.} If $N(g)=0$ then $|N(g)2^d/F_d-\mathfrak S_y(g)|\ge\sigma_y$. Hence, by the above and Proposition~\ref{tail},
\[\limsup_{d\to\infty}\frac{\#\{g:\deg g=d,\ N(g)=0\}}{2^d}\ \le\ \frac{3\,\eta(y)+3\,\tau(L_0,k_0)}{\sigma_y^{2}} .\]
As $\sigma_y^{-1}=O(y)$, choose $y$ so that $\eta(y)/\sigma_y^2$ is small, then $L_0,k_0$ so that $\tau(L_0,k_0)/\sigma_y^2$ is small. This proves Theorem~\ref{D}, and the mean-square statement following it.

\section{Numerical checks}\label{num}
Ancillary file: \texttt{VERIF\_densite\_un.py} (pure Python, self-contained, no argument; about one minute). These computations test the statements in small degree; they are not part of the proof. The verifier replays the checks in a reduced range (moduli of degree $\le6$, five moduli for equidistribution, $d=14$, and the explicit elements); the larger ranges quoted below were computed with separate programs.
\begin{itemize}
\item Theorem~\ref{L}: the orbit of $(1,0)$ equals $\Prim(m)$ for all $1022$ moduli of degree $1$ to $9$, and for $P^2$ with $P$ of degree $5$ (all six) and degree $6$ (three of them), $(T^3+T+1)^4$, $(T^3+T^2+1)^4$, the three $P^3$ of degree $12$, $(T^2+T+1)^5$, $(T^2+T+1)^6$, $T^{12}$, $(T+1)^{11}$. The order of $H_m$ was computed for $22$ moduli; it equals $|\SL(A/m)|$ for $T^e$ ($e\le6$), $(T^2+T+1)^2$, $(T^3+T+1)^2$, and has index $2$ for $T^3(T+1)^3$ (where the orbit is nevertheless full).
\item Explicit elements $\kappa$ and $\kappa_A\kappa_B$ of Section~\ref{explicit}: $18$ primes of degree $2$ to $6$, $i=1,2,3$, random lifts, $270$ trials, exact congruence in all cases.
\item Lemma~\ref{kappa}: $2000$ random trials; congruence of Proposition~\ref{bloc}: $600$ trials ($a\le6$, $b\le4$).
\item Theorem~\ref{E}, $\psi=1$: relative deviation from the uniform law on $\Prim(m)$ below $10^{-12}$ at $n=60$ for five moduli, including $T^3(T+1)^3$.
\item Theorem~\ref{E}, $\psi\ne1$: the energy $\sum r(\theta)^2$ of the stratum $(L,k)=(0,3)$ is $3.6\cdot10^{-6}$ ($d=12$), $3.8\cdot10^{-8}$ ($16$), $1.9\cdot10^{-9}$ ($18$), $5.9\cdot10^{-10}$ ($20$).
\item Singular series, $d=14$ (all $16384$ polynomials): every $g$ has $N(g)>0$; the mean of $|N(g)2^d/F_d-2\varphi(g)/|g||^2$ is $0.0018$, against $0.26$ for the mean of $|N(g)2^d/F_d-1|^2$.
\end{itemize}

\end{document}